\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={Measuring the cost of refitting},pdfauthor={Kunal Tyagi},
pdfsubject={Scalar measurements of training loss, test risk and optimism}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\DeclareMathOperator{\Cov}{Cov}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}
\newcommand{\eps}{\varepsilon}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\sign}{\operatorname{sign}}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries Measuring the cost of refitting\par}
\vspace{.44em}
{\large Scalar measurements of training loss, test risk and optimism\par}
\vspace{.55em}
Kunal Tyagi \quad {\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par
\vspace{.3em}
{\small 1 January 2027}
\end{center}

\begin{abstract}
We ask what scalar averages of paired data reveal about least squares on $k$ fresh examples when the input law and second moments are known. For the expected optimized training loss divided by the population minimum, the exact deterministic and randomized costs at error $\epsilon$ are of orders $h/\epsilon$ and $\min\{\epsilon^{-2},(h/\epsilon)^{2/3}\}$, where $h=\min(d,k)$. The distinct-position interactions form a positive operator of controlled trace. Fresh-test risk behaves differently. No finite uniform budget suffices for unregularized test risk or optimism even with isotropic unit inputs in two dimensions and binary labels. We give formulas for ordinary ridge and a nuclear bound at positive penalties. For training loss we determine the dependence on one-dimensional dynamic range, show why equal row lengths do not suffice in higher dimension, and prove that any deterministic finite menu fixed before disclosure can fail at population loss one. With fixed bounds on the conditional second and unconditional fourth moments of the normalized residual, we give variance-sensitive query bounds and the sharp paired-sample rate $\epsilon^{-2}+\sqrt h/\epsilon$ in every dimension at constant confidence.

\end{abstract}

\section{The experiment}

A data holder can report how often each input occurs and release second moments with the response. These statistics determine the optimal population linear predictor. A separate question is how much training loss would remain after a new fit on a batch of a specified size. The cost is averaged over fresh batches. It measures the tendency to fit fluctuations in a finite sample, without asking for a trained predictor to deploy.

Suppose the analyst can request additional scalar averages over the paired data. With finite input and response alphabets, one can always request every joint probability. We ask for costs that need no bound on the alphabet size. We count the number of returned real numbers. Evaluating even one such average can require a pass over the entire dataset. The model does not charge for this pass, the description of a function, numerical precision or computation with disclosed quantities. Section~\ref{sec:implement} discusses implementation and exposes costs hidden by the model.

\subsection{Definitions}

Let $(X,Y)$ have a finite law $P$ on $\R^d\times\R$, and allow $d$ and the support size to vary. Define
\[
 L=\min_\beta \E(Y-X^\T\beta)^2>0,\qquad
 R_k=\frac{1}{L}\E\min_\beta\frac1k\sum_{i=1}^k(Y_i-X_i^\T\beta)^2
\]
for $k\ge2$ independent identically distributed draws. Repetitions count. The empirical minimizer can depend on the entire batch. We have $0\le R_k\le1$ by evaluating a population minimizer on every batch. The statistic concerns the optimized \emph{training} loss. Section~\ref{sec:optimism} studies the distinct fresh-test target and the difference between these risks.

The analyst receives $k$, the entire input law, $\E XY$ and $\E Y^2$. It can choose a real-valued function $f$ and obtain the exact scalar $\E f(X,Y)$, then choose another function, and so on. Choices and outputs are jointly Borel measurable in observations and random seeds. For deterministic algorithms require worst-case absolute error at most $\epsilon$. For randomized algorithms require this accuracy with probability at least $2/3$ on every law. Budgets count the maximum number of queries. There is no limit on the complexity of postprocessing.

\begin{theorem}[Measurement cost]\label{th:cost}
Write $h=\min(d,k)$. Uniformly for $d\ge1$, $k\ge2$ and $0<\epsilon\le\epsilon_0$ with $\epsilon_0$ an absolute constant, the minimax numbers of measurements satisfy
\[
 q_{\rm det}(d,k,\epsilon)\asymp h/\epsilon,\qquad
 q_{\rm rand}(d,k,\epsilon)\asymp
 \min\{\epsilon^{-2},(h/\epsilon)^{2/3}\}.
\]
All upper measurements can be specified simultaneously after the disclosure. One uses a squared residual and all others are linear in the residual, with coefficients polynomial in the input. The lower bounds allow even the full response marginal to be disclosed, arbitrary real functions and adaptive choices. They hold for inputs of norm at most one and responses in $\{-1,0,1\}$. If $d\ge k$, they hold even for unit inputs and fair binary responses with population loss one.
\end{theorem}

\noindent
There are two regimes. For fixed batch size the powers of inverse accuracy are one and two thirds. For $h\ge\epsilon^{-2}$ the randomized budget no longer grows with $h$, while the deterministic budget still increases linearly in $h$. These are costs uniform over all finite input laws. On any particular $N$-point support, $N$ conditional means and one more scalar always suffice.

\smallhead{What changes the cost?}
For unit inputs in dimension two the optimized training fraction remains uniformly estimable. Theorem~\ref{t:separation} shows that fresh-test risk can be arbitrarily harder even under exact isotropy. A one-dimensional scale restriction changes both training rates to logarithmic at fixed batch size, with the full transition in Theorem~\ref{t:range}. In dimension two a bound on row norms or population leverage is insufficient. Even at population loss one, any finite deterministic menu fixed before seeing the input law can leave almost the entire unit interval unresolved as $k$ grows (Theorem~\ref{th:before}). The scalar model and genuine samples are compared in Section~\ref{sec:noise}.

\smallhead{The arithmetic model.}
On a one-dimensional support spanning $[1/\kappa,1]$ in magnitude, the separated scales used in one converse can require $\log\kappa$ of order $1/\epsilon$. An input on a fine dyadic grid can then need order $1/\epsilon$ fractional bits. A symbolic exponent representation has a different cost. No such precision is charged in Theorem~\ref{th:cost}.
\subsection{Prior work and distinctions}

Estimating model quality can be cheaper than learning. Kong and Valiant~\cite{kong} estimate explainable variance from samples. Bogdanov and Taschin~\cite{bog} study distance to linearity on the Boolean cube, with different costs for chosen evaluations and samples. Active regression~\cite{chen,vol} uses a known design and acquires selected labels. Active testing~\cite{koss} estimates the risk of a given predictor. These questions have different targets or observations. In particular, the dimension-free count in Theorem~\ref{th:cost} cannot be interpreted as a bound on the number of individual labels.

Random-design learning curves have an extensive literature~\cite{review,lou,surrogate,mis}. We use an exact finite operator with no asymptotic model of the input spectrum. The projection identity for a given regression design is standard. The useful extra facts here are positivity after removing self-interactions, a trace bound linear in $k$ and matching measurement lower bounds. Inner-product sketches~\cite{dal}, residual sketches~\cite{li} and leading-subspace removal followed by random probing~\cite{hutch} supply close algorithmic precedents. We have free access to the operator through the input law. The unknown vector consists of conditional response means.

Foucart~\cite{foucart} treats optimal quadratic recovery from a given linear observation map over an ellipsoid. Juditsky and Nemirovski~\cite{jn} study linear and quadratic forms with noisy indirect observations. Krieg, Novak and Ullrich~\cite{knu} bound the gains of adaptivity and randomization when approximating linear operators. Our converse concerns a nonlinear scalar target with freely chosen exact measurements on a bounded cube. A lower bound for recovering a whole vector would not by itself establish a lower bound for its squared norm.

The adaptive lower bound uses independent latent vectors, an information inequality on affine slices and polynomial anti-concentration under log-concave measures \cite{cw}. It gives a spectral obstruction for general quadratic functionals, including indefinite ones. The later finite-menu construction relies only on a finite-dimensional span and separability. All constructions are given here.
\section{The operator for distinct positions}

Index the positive-probability inputs by $x\in\mathcal X$, write $p_x=\Pp(X=x)$, and choose the minimum-norm population optimizer $\beta_*$ from the disclosed moments. Let
\[
 e=\frac{Y-X^\T\beta_*}{\sqrt L},\qquad
 v_x=\sqrt{p_x}\,\E[e\mid X=x].
\]
Here $L$ itself follows by the normal equations. Thus $\E e^2=1$, $\E Xe=0$ and $\|v\|^2\le1$. For a batch let $D$ have rows $X_i^\T$. Its hat matrix $H=D(D^\T D)^\dagger D^\T$ is the orthogonal projection onto its column space. We also allow
\[
 H=D(D^\T D+\lambda I)^{-1}D^\T,\qquad\lambda>0 .
\]
This corresponds to adding $\lambda\|\beta-\beta_*\|^2$ to the sum of squares before dividing by $kL$. Denote the corresponding fraction by $R_{k,\lambda}$ with $R_{k,0}=R_k$. The penalty is centered at the population solution.

\begin{theorem}[Positive interaction kernel]\label{th:kernel}
Define from the input law alone
\[
 a(x)=\E[H_{11}\mid X_1=x],\qquad
 K_{xz}=(k-1)\sqrt{p_xp_z}\,\E[H_{12}\mid X_1=x,X_2=z].
\]
For every $\lambda\ge0$,
\begin{align}
 R_{k,\lambda}&=1-\E[a(X)e^2]-v^\T K v,\label{eq:decomp}\\
 0\preceq K&\preceq I-\diag(a),\qquad \tr K\le\min\{d,(k-1)/2\} .\label{eq:kernel}
\end{align}
The diagonal here is indexed by input \emph{values}. The two positions used to define $K$ are always distinct, including when the input values agree.
\end{theorem}

\begin{proof}
Fitting the residual vector $\mathbf e$ in normalized coordinates gives optimized cost $(\|\mathbf e\|^2-\mathbf e^\T H\mathbf e)/k$, by completing the square. Positions are exchangeable. Conditional on all inputs, residuals at different positions are independent, including at duplicate inputs. Expanding the quadratic form gives \eqref{eq:decomp}. Moreover replacing the residuals by deterministic values $u_x/\sqrt{p_x}$ shows that $u^\T(\diag(a)+K)u\le\|u\|^2$, since $H\preceq I$. This does not by itself prove positivity of $K$.

First take $\lambda>0$. Fix the $k-2$ other inputs, and let $B=(\lambda I+\sum_{i=3}^kX_iX_i^\T)^{-1}$. For two proposed first rows $x,z$, set
\[
 s=x^\T Bx,\qquad t=z^\T Bz,\qquad c=x^\T Bz .
\]
Adding those rows to the fit gives the leading two-by-two block $J(I+J)^{-1}$ with $J=\left(\begin{smallmatrix}s&c\\c&t\end{smallmatrix}\right)$ by the rank-two inverse update. Thus
\begin{equation}\label{eq:series}
 H_{12}(x,z)=\frac{c}{(1+s)(1+t)-c^2}
 =\sum_{j=0}^{\infty}\frac{c^{2j+1}}{(1+s)^{j+1}(1+t)^{j+1}} .
\end{equation}
The series converges since $c^2\le st$. Each summand is a Gram kernel. In fact it is the inner product of $(B^{1/2}x)^{\otimes(2j+1)}/(1+s)^{j+1}$ with the corresponding tensor for $z$. This proves positivity for the fixed background, hence also after expectation and diagonal rescaling. At $x=z$, the value in \eqref{eq:series} is $s/(1+2s)\le1/2$. Sum with weights $(k-1)p_x$ for the trace bound.

For a second bound, the interaction of two identical inputs equals their common diagonal entry. Dropping one copy can only increase the diagonal entry for the other, from $s/(1+2s)$ to $s/(1+s)$. Averaging over the common input and the $k-2$ background draws now gives expected leverage for one of $k-1$ iid rows as an upper bound. Multiplying by $k-1$ gives the expected trace of that smaller hat matrix, at most $d$.

Finally, for each fixed batch the ridge hat matrix converges to its orthogonal projector as $\lambda\downarrow0$, by singular value decomposition. All entries are bounded by one. The inequalities survive the limit, both for a fixed background and for the averaged kernel.
\end{proof}

\smallhead{An implication of the sign.}
One can always estimate $R_{k,\lambda}$ from above using just the first term $1-\E[a(X)e^2]$. This estimate is exact when the conditional residual means vanish. The improvement from nonzero conditional means is nonnegative even if some individual cross terms of a fitted design are negative. The tensor expansion concerns a conditional expectation with two specified positions. Removing the diagonal of an individual positive matrix would in general destroy positivity.

\section{Turning the kernel into queries}

\begin{proof}[Upper bounds in Theorem~\ref{th:cost}]
The diagonal term in \eqref{eq:decomp} costs one measurement. Each desired linear functional $u^\T v$ costs one more, since
\[
 u^\T v=\E\left[\frac{u_X}{\sqrt{p_X}}\,e\right].
\]
Any function on a known finite input support equals a polynomial there. For instance the function taking value one at $x$ and zero at the other inputs is represented by
\[
 P_x(z)=\prod_{a\in\mathcal X\setminus\{x\}}
 \frac{\|z-a\|^2}{\|x-a\|^2}.
\]
Thus the measurements can be smooth on all of Euclidean space. This interpolation is an existence argument. For a dataset one can simply use a table.

Write $\lambda_1\ge\lambda_2\ge\cdots$ for the eigenvalues of $K$, padding by zero, and $K_{>m}$ for what remains after removing the top $m$ directions. By \eqref{eq:kernel},
\[
 0\le v^\T K_{>m}v\le\lambda_{m+1}
 \le\min\{1,h/(m+1)\}.
\]
Measuring the first $m$ coefficients of $v$ gives their exact contribution. Taking $m=\lceil h/\epsilon\rceil$ suffices deterministically. Stop earlier if the rank is exhausted.

For the remainder use $s$ independent standard normal vectors $g_j$ and estimate
\[
 T=v^\T K_{>m}v,\qquad
 \widehat T=\frac1s\sum_{j=1}^s(g_j^\T K_{>m}^{1/2} v)^2 .
\]
This uses $s$ more scalar measurements. The mean is $T$ and the variance is $2T^2/s$. With $m=0$ it suffices to take $s=\lceil6/\epsilon^2\rceil$ by Chebyshev. Alternatively take $m=s=\lceil 4(h/\epsilon)^{2/3}\rceil$. Then the variance is at most $2h^2/m^3\le\epsilon^2/16$. Choose the cheaper prescription. All directions depend on the input law, $k$, the chosen penalty and independent random bits only.
\end{proof}

The last phrase permits ideal real random draws. A discrete Rademacher vector in any fixed basis gives the same variance upper bound by expanding the fourth moment. Thus the randomized result needs no encoding trick in the randomness. An exact real answer is still a strong observation.

\section{A family hiding a norm in the labels}\label{sec:lower}

A lower bound must allow a much more general measurement than a projection onto a known eigenvector. We construct a family where the expectation of \emph{any} function of a single example is affine in the hidden parameter. A single answer then gives at most one real linear measurement of that parameter, even if the analyst can choose the next function after seeing all previous answers.

\begin{lemma}[Triangle family]\label{lem:triangle}
For integers $n\ge1$ and $k\ge2$, there is a family indexed by $\theta\in[-1,1]^n$ with $L=1$, unit inputs and binary responses $\pm1$. Both marginals and every joint moment through degree two are fixed. Every scalar query is affine in $\theta$. For known constants $A_0,\gamma$,
\[
 R_k=A_0-\gamma\frac{\|\theta\|^2}{n},\qquad
 \gamma\ge c_0\min(1,k/n)
\]
with $c_0>0$ absolute.
\end{lemma}

\begin{proof}
Let $b=\lceil k/n\rceil$. Use $2nb$ mutually orthogonal two-dimensional planes. Each carries one regular triangle centered at zero, of unit circumradius. Sample a plane uniformly and then one of its three vertices uniformly as $X$. Index planes by $(i,j,\eta)$ for $1\le i\le n$, $1\le j\le b$, $\eta\in\{-1,1\}$. Given that plane, choose $Y\in\{-1,1\}$ of mean $\eta\theta_i$ independently of the vertex. The signs of the planes make the response marginal fair. Each triangle sums to zero, so $\E XY=0$. The population optimizer is zero and $L=1$. Since all atom weights are affine, so is any scalar answer for a fixed test function.

For the empirical projector, entries between examples on different planes are zero. Write $w=1/(2nb)$ for the mass of a plane. Conditional on both first positions being on a specified plane, let $u$ be the average of $H_{12}$ over their vertices and the other draws. This number does not depend on the plane. On the event of no further draw there, distinct vertices are linearly independent and have zero interaction. Identical vertices have interaction $1/2$. The average on the event is therefore $1/6$.

For every other fixed background the three-by-three matrix of possible first-row and second-row interactions is positive semidefinite by the proof of Theorem~\ref{th:kernel}. Its average over the nine pairs of vertices is nonnegative. Hence
\[
 u\ge(1-w)^{k-2}/6\ge1/12
\]
by $kw\le1/2$. Summing the contributions of all planes gives
\[
 R_k=1-\E H_{11}-(k-1)wu\,\frac{\|\theta\|^2}{n}.
\]
Since $nb\le2\max\{n,k\}$ and $k-1\ge k/2$, we may take $c_0=1/96$.
\end{proof}

\smallhead{Compression to $k$ dimensions.}
For the unit-norm result, take a generic isometric embedding of each plane separately into $\R^k$, with independent uniformly oriented two-frames. For a fixed list of $k$ sampled vertices, the subspaces spanned within the respective planes have total dimension at most $k$. Their independent orientations make the sum direct almost surely. Indeed, a random subspace of dimension $s$ meets a fixed subspace of dimension at most $k-s$ trivially almost surely, as follows by taking the span of independent Gaussian columns. The rank of the design is preserved. Its new columns are linear combinations of its old columns, so the batch projector is unchanged. There are finitely many possible lists. We can fix one choice preserving every projector at once. Zero triangle sums and unit row norms are preserved as well. This is the usual generic rank-preservation principle for finite configurations~\cite{trunc}.

\subsection{A dimension-sensitive construction}

The preceding family still uses $k$ features. The next family recovers the sharp dependence for \emph{every} dimension, at the cost of a large dynamic range.

\begin{lemma}[Separated scales]\label{lem:axes}
Let $d\ge1$, $k\ge2$, $n\ge1$, $h=\min(d,k)$. There is a family indexed by $\zeta\in[-1,1]^n$, with $\|X\|\le1$ and $Y\in\{-1,0,1\}$, for which both marginals and moments through degree two are fixed, all scalar queries are affine and
\[
 R_k=A_0-\gamma\frac{\|\zeta\|^2}n,\qquad
 \gamma\ge\frac{1}{512}\min(1,h/n).
\]
\end{lemma}

\begin{proof}
Write $g=\min(h,n)$ and partition $n$ slots as evenly as possible among $g$ coordinate axes. Give each slot mass $w=g/(4kn)$ and put the rest at $(0,0)$. For slot $i$ in position $j\ge1$ on its axis, use $a=512^{-j}$ and take the signed scalar coordinate $x$ uniformly among $\{\pm a,\pm2a\}$. Write $b_i(x)=\sign(x)$ at the smaller magnitude and $b_i(x)=-\sign(x)/2$ at the larger one. Given this input, the binary response has mean $b_i(x)\theta_i$ for a parameter $|\theta_i|\le1$ specified below. Both $\E b_i(x)$ and $\E[x b_i(x)]$ vanish. Thus the marginals and second moments are fixed, $\beta_*=0$ and $L=nw$.

Let $M_{ij}$ be the expectation of $b_i(x)H_{12}b_j(z)$ given the first two slots $i,j$, averaging over their inputs and the background. This matrix is positive semidefinite by \eqref{eq:series} and its zero-penalty limit, with the same conclusion for every fixed background. By \eqref{eq:decomp},
\[
 R_k=1-\E[a(X)e^2]-\frac{(k-1)w}{n}\theta^\T M\theta .
\]
The diagonal measurement is independent of $\theta$ since $Y^2$ is fixed given $X$.

Different axes do not interact. On a common axis,
$H_{12}=xz/(x^2+z^2+S)$ with $S$ the background sum of squares on that axis. Its probability of being free of background points is at least $1-(k-2)\lceil n/g\rceil w\ge1/2$. For $i=j$ and $S=0$ the four magnitude combinations give the average $(1/2-2/5+1/8)/4=9/160$. With other backgrounds the diagonal average is nonnegative. Hence $M_{ii}\ge9/320$. For slots $l$ positions apart on the same axis, $|H_{12}|\le 2\cdot512^{-l}$ by the ratio of magnitudes. Every off-diagonal absolute row sum of $M$ is at most $4/511$.

Let $D_0$ be the diagonal of $M$ as a matrix, and set
\[
 I+T=D_0^{-1/2} M D_0^{-1/2},\qquad
 B=\tfrac18 D_0^{-1/2}(I+T)^{-1/2}.
\]
In maximum absolute row-sum norm $\|T\|_\infty<0.28$. The binomial series bounds
$\|B\|_\infty\le\sqrt{320/9}/(8\sqrt{1-0.28})<1$. Thus $\theta=B\zeta$ stays in the cube and all atom probabilities are affine in $\zeta$. Since $B^\T M B=I/64$, the coefficient is $\gamma=(k-1)w/64$, as asserted.
\end{proof}

We henceforth write $\theta$ for the free cube parameter in either family. For $d<k$ use Lemma~\ref{lem:axes}. For $d\ge k$ either family works, padding with zero coordinates as needed.

\begin{proof}[Deterministic lower bound]
Follow the query sequence at $\theta=0$. With $q$ answers, all parameters in the intersection of the cube with a linear subspace of codimension at most $q$ follow that same sequence. A vertex of this section has at least $n-q$ saturated coordinates. Otherwise a nonzero direction in the subspace vanishing at all the saturated coordinates would give a two-sided perturbation in the section. For $q\le n/2$ the two possible target values thus differ by at least $\gamma/2$. Choose $n=\lfloor c h/\epsilon\rfloor$ for a sufficiently small fixed $c$ and then $\epsilon_0$ sufficiently small. The lower bound on $\gamma$ makes this difference greater than $2\epsilon$. This proves the deterministic claim.
\end{proof}

\section{What adaptive projections leave uncertain}

For the randomized converse, choosing an unseen vertex separately for each random seed would not produce a single hard law. We give a common bounded prior. The key step is to split a hidden vector into two independent latent vectors and even allow the analyst separate answers about them.

\begin{theorem}[Adaptive quadratic information on a cube]\label{th:quad}
Let $A$ be a real symmetric $n\times n$ matrix and let $\sigma_j$ be its singular values in decreasing order. The target on $[-1,1]^n$ is
$F(\theta)=\theta^\T A\theta+b^\T\theta+c$, with known coefficients. For every integer $t\ge1$ with $2(q+t)<n$, a randomized estimator using at most $q$ adaptive exact affine observations must, on some input, incur absolute error at least
\[
 c_1\frac{t}{n}\left(\sum_{j>2(q+t)}\sigma_j^2\right)^{1/2}
\]
with probability at least $1/2$, for an absolute $c_1>0$. In particular, if $q\le n/8$ and $\sigma_n\ge a$, this scale is at least $c_2a\sqrt n$ for all sufficiently large $n$.
\end{theorem}

This statement includes indefinite matrices. A universal guarantee in terms of the full Frobenius norm would be false. A rank-one form is recovered from a single scalar projection when $b=0$. The proof uses a single bounded prior for every algorithm and every matrix of a given dimension. We include the affine-slice argument and specify the polynomial small-ball inequality used at the final step.

\begin{proof}
Let $U,V$ be independent, with iid coordinates of density
\[
 f(t)=\cos^2(\pi t/2)\,\ind_{\{|t|\le1\}},
 \qquad \theta=(U+V)/2 .
\]
For any query allow one separate linear observation of each vector. This suffices to simulate an answer on $\theta$. Condition throughout on the algorithm's random seed. After $q$ steps, conditional on the enlarged transcript, the two vectors remain independent and each has density proportional to the original product density on an affine slice of dimension at least $n-q$.

Here is a justification for adaptive rows. At each step condition first on the previous transcript. The two query directions are now fixed. For each factor, if the projection onto its current tangent space is zero then its answer is already known. Otherwise take one orthonormal coordinate along that projected direction. Conditioning fixes the coordinate, with constant Jacobian on this slice. The residual density is just the restriction of the previous one, up to normalization. The two separate answers preserve the product structure. Iterating proves the assertion for almost every transcript, including dependent or repeated queries.

\smallhead{Curvature of the conditional law.}
Consider one of the two slices. Let $P$ denote orthogonal projection onto its tangent space. The conditional score, meaning the derivative along the slice of the log density, is the projection $P s(u)$ of the original score with coordinates $s_i(u)=-\pi\tan(\pi u_i/2)$. Let $J$ be its conditional second-moment matrix. By the tower property and contraction under projection,
\[
 \E\tr J\le\E\|s(U)\|^2=n\pi^2 .
\]
The identity follows from $\int_{-1}^1\sin^2(\pi t/2)\,dt=1$. The same estimate holds for $V$. By Markov's inequality, with probability at least $3/4$ both conditional traces are at most $8\pi^2 n$.

For any unit tangent vector $a$, integration by parts on the slice gives
\[
 \E\big[\langle a,U-\E[U\mid\mathcal T]\rangle
                 \langle a,P s(U)\rangle\mid\mathcal T\big]=-1 ,
\]
where $\mathcal T$ is the enlarged transcript. The product density extended by zero is continuously differentiable with compact support, and its boundary values vanish. This computation therefore holds on almost every slice with positive normalizing integral. If $\Sigma_U$ denotes conditional covariance, Cauchy--Schwarz gives
$(a^\T\Sigma_U a)(a^\T J a)\ge1$.

On the event of bounded trace, at most $t$ eigenvalues of $J$ exceed $8\pi^2 n/t$. The tangent space has dimension at least $n-q$. Thus a subspace of dimension at least $n-q-t$ has covariance quadratic form bounded below by $\eta=t/(8\pi^2 n)$. By the min--max principle the covariance has at least that many eigenvalues above or equal to $\eta$. Let $P_U,P_V$ project onto the corresponding covariance eigenspaces. If $\Sigma_U,\Sigma_V$ are the conditional covariance matrices, then
\[
 \tr(A\Sigma_U A\Sigma_V)\ge\eta^2\|P_U A P_V\|_F^2
 \ge \eta^2\sum_{j>2(q+t)}\sigma_j^2 .
\]
The first inequality follows by positive semidefinite order in each covariance. For the second, $A-P_U A P_V=(I-P_U)A+P_U A(I-P_V)$ has rank at most $2(q+t)$, so apply the best low-rank approximation inequality.

\smallhead{From variance to probability.}
Write $U_0,V_0$ for the conditionally centered vectors. In $F$, the mixed term $U_0^\T A V_0/2$ is orthogonal in conditional mean square to any sum of a function of $U$ and a function of $V$. Thus the conditional variance is at least $\tr(A\Sigma_U A\Sigma_V)/4$. For a transcript-based estimate $a_0$, the polynomial $G=F-a_0$ has conditional second moment at least that large. The two slice densities and their product are log-concave since $\log\cos(\pi t/2)$ is concave inside the interval. In orthonormal coordinates on the slices, the Carbery--Wright inequality \cite[Theorem 8]{cw} for degree at most two gives
\[
 \Pp\{|G|\le u\mid\mathcal T\}
   \le C\left(\frac{u}{(\E[G^2\mid\mathcal T])^{1/2}}\right)^{1/2}
\]
when the denominator is positive. Choose $c_1$ small enough that this probability is at most $1/4$ at the displayed error scale. The good transcripts have probability at least $3/4$, so averaging gives failure probability at least $9/16$ under the prior. This implies the asserted worst-case bound after averaging over seeds. For a zero tail the statement is trivial. Take $t=\lfloor n/8\rfloor$ for the last assertion.
\end{proof}

\begin{corollary}[Squared norm on a cube]\label{lem:cube}
After at most $n/8$ adaptive observations, the target $\|\theta\|^2/n$ has worst-case error at least $c_2/\sqrt n$ with probability at least $1/2$, including for randomized estimators. This follows with $A=I/n$.
\end{corollary}

\begin{proof}[Randomized lower bound in Theorem~\ref{th:cost}]
On either family all disclosed data are fixed and each answer reduces to one linear measurement of $\theta$ plus a known constant. By Corollary~\ref{lem:cube}, error below
\[
 c\,\min\{n^{-1/2},\,h n^{-3/2}\}
\]
requires $\Omega(n)$ queries. Take $n$ the integer part of a sufficiently small absolute constant times $\min\{\epsilon^{-2},(h/\epsilon)^{2/3}\}$. The displayed error is then greater than $\epsilon$ and $n$ is sufficiently large for small enough $\epsilon_0$. This completes the proof.
\end{proof}

\smallhead{Why exact answers do not trivialize the lower bound.}
A finite list of possible parameter vectors could be encoded in one generic real projection. Even a countable set of possible joint laws on a known finite alphabet, for example all rational frequency vectors, can be distinguished by one generic projection. The collision hyperplanes form a null set. The present family has finitely many atoms in each observation law, but its atom masses range continuously. Even arbitrary functions of one example preserve this linear dependence. The proof does not apply to measurements of two jointly sampled examples with arbitrary interactions or to a query that directly optimizes a population objective.

\section{Test error and optimism}\label{sec:optimism}

For a known center $\beta_0$ let $\widehat\beta$ minimize the batch sum of squares plus $\lambda\|\beta-\beta_0\|^2$. At $\lambda=0$ choose the least-squares solution closest to $\beta_0$. This tie rule matters on rank-deficient batches. Choosing $\beta_0=0$ gives ordinary ridge at positive penalties and the usual minimum-norm rule at zero. Write $R^{\rm pen}$ for the expected minimized objective divided by $kL$, $R^{\rm train}$ for the expected \emph{unpenalized} training loss at this solution divided by $kL$, and $R^{\rm test}=\E(Y_{\rm new}-X_{\rm new}^\T\widehat\beta)^2/L$ on an independent row. Optimism means $R^{\rm test}-R^{\rm train}$. This uses the random-design distinction in \cite{rt,patil}. Distributional assumptions controlling inverse sample covariance are consequential for risk \cite{mourtada,hsu}.

Set $\Sigma=\E XX^\T$, $A=(D^\T D+\lambda I)^{-1}$ using a pseudoinverse at zero, $H=DAD^\T$ and $u=(\beta_*-\beta_0)/\sqrt L$. For any permutation-equivariant symmetric $k$-by-$k$ matrix $J$ of the inputs define
\[
 d_J(x)=k\,\E[J_{11}\mid X_1=x],\qquad
 (T_J)_{xz}=k(k-1)\sqrt{p_xp_z}\,\E[J_{12}\mid X_1=x,X_2=z],
\]
and write $\mathcal Q(J)=\E[d_J(X)e^2]+v^\T T_J v$. Then $\mathcal Q(J)=\E[\mathbf e^\T J\mathbf e]$ by conditional independence. For an equivariant vector $c$ of the inputs put $\mathcal L(c)=k\,\E[e\,\E(c_1\mid X_1=X)]$, where the inner expectation uses the disclosed design alone.

\begin{theorem}[Finite-sample risk operators]\label{t:out}
Let $G=DA\Sigma A D^\T$, $J_0=2H-H^2$ and $r=(I-AD^\T D)u$. Thus $r=\lambda Au$ at a positive penalty, while $r$ is the projection of $u$ onto $\ker D$ at zero. The exact expressions are
\begin{align*}
 R^{\rm pen}&=1-\mathcal Q(H)/k
   +[2\lambda\mathcal L(DAu)+\lambda\|u\|^2-\lambda^2\E u^\T A u]/k,\\
 R^{\rm train}&=1-\mathcal Q(J_0)/k
   +[2\lambda\mathcal L((I-H)DAu)+\lambda^2\E\|DAu\|^2]/k,\\
 R^{\rm test}&=1+\mathcal Q(G)
     -2\mathcal L(DA\Sigma r)+\E r^\T\Sigma r .
\end{align*}
For $\lambda>0$,
\[
 \|T_G\|_*\le 3k(k-1)\|\Sigma\|_{\op}\,\tr(\Sigma)/\lambda^2 ,
\]
where $\|\cdot\|_*$ denotes nuclear norm. In particular ordinary penalized ridge needs only one extra linear query beyond the centered construction. Test error and optimism each admit spectral truncation with error bounded by the first omitted absolute eigenvalue of their respective interaction operators, plus no error for the diagonal and linear terms if measured exactly.
\end{theorem}
\begin{proof}
The solution is $\beta_0+A D^\T(Y_{\rm batch}-D\beta_0)$. At zero penalty the increment from the center lies in the row space, verifying the tie rule. The displacement from $\beta_*$ divided by $\sqrt L$ is $AD^\T\mathbf e-r$. Completing the square gives the first formula. Squaring $(I-H)\mathbf e+Dr$ and using $Dr=\lambda DAu$ gives the second. The population normal equations give the test fraction as one plus the expected squared $\Sigma$-seminorm of the displacement. The three identities follow. The spectral assertion uses $\|v\|\le1$ and symmetry, also for the difference of the test and training operators.

For the nuclear bound use $B,s,t,c$ from \eqref{eq:series} at a fixed background. Write $w(x,z)=(Bx)^\T\Sigma(Bz)$, $b_x=w(x,x)/(1+s)$ and $\Delta=(1+s)(1+t)-c^2$. From
$Ax=((1+t)Bx-cBz)/\Delta$ and its counterpart for $Az$,
\[
 G_{12}(x,z)=P(x,z)-(b_x+b_z)J(x,z),
\quad
 P=\frac{[(1+s)(1+t)+c^2]w(x,z)}{\Delta^2},\quad
 J=\frac{c(1+s)(1+t)}{\Delta^2}.
\]
Both $P,J$ are Gram kernels. Expand $(1-c^2/((1+s)(1+t)))^{-2}$ with nonnegative coefficients and take tensor products as in \eqref{eq:series}. For identical arguments $P(x,x)\le w(x,x)$ and $J(x,x)=s(1+s)^2/(1+2s)^2\le s$. Also $b_x\le\|\Sigma\|_{\op}/\lambda$. Rescale by $\sqrt{p_xp_z}$. The nuclear norms of the two rescaled Gram matrices are their traces, at most $\|\Sigma\|_{\op}\tr(\Sigma)/\lambda^2$ and $\tr(\Sigma)/\lambda$ respectively. Multiplication on either side by $\diag(b)$ costs at most $\max b_x$. Averaging and inserting $k(k-1)$ gives the bound.
\end{proof}

\smallhead{Finite costs at positive penalty.}
For any symmetric interaction matrix with nuclear norm $S$ and operator norm $B_0$, one can estimate its quadratic term deterministically with at most $\lceil S/\epsilon\rceil$ projections. A randomized alternative uses
\[
 O\left(1+\min\{(B_0/\epsilon)^2,(S/\epsilon)^{2/3}\}\right)
\]
projections. Indeed split the positive and negative spectral parts and apply the projection and probing argument of Section~3 to each, using absolute tail bound $\min(B_0,S/(m+1))$ and error $\epsilon/2$ at failure probability $1/6$ per part.

For $T_G$ one may take $B_0=k\|\Sigma\|_{\op}/(4\lambda)$. Singular values of $DA$ are bounded by $1/(2\sqrt\lambda)$, so $0\preceq G\preceq (B_0/k)I$. Substitution of deterministic responses as in Theorem~\ref{th:kernel} puts both $T_G+\diag(d_G)$ and $\diag(d_G)$ in $[0,B_0 I]$. Their difference has the required norm. For $T_{J_0}/k$ the analogous bound is one since $0\preceq J_0\preceq I$. Its nuclear norm is at most $h+3(k-1)\tr(\Sigma)/\lambda$ by $J_0=H+\lambda DA^2D^\T$ and the same nuclear argument with $\Sigma$ inside $G$ replaced by $I$. Add the bounds for optimism. These estimates are finite uniformly on unit inputs. The inverse powers of $\lambda$ do not imply sharp dependence on the penalty.

\begin{theorem}[Unbounded uniform cost for fresh-test prediction]\label{t:separation}
Fix any $k\ge2$. With $\lambda=0$ and the minimum-norm rule, neither $R^{\rm test}$ nor optimism has a finite worst-case measurement budget at any fixed finite additive accuracy. This holds in dimension two on the unit circle, with $\Sigma=I/2$, $L=1$, fair binary responses and both marginals disclosed. The lower bound allows adaptive randomized measurements. On some such laws $T_G$ takes both signs on the subspace of feasible conditional mean perturbations.
\end{theorem}

\begin{proof}
Take $n$ triples of planar unit vectors, each triple obtained by rotations of $120$ degrees from its first member. Choose the first directions generically so that the $3n$ unoriented lines are distinct. Call each such unit vector $u_j$ a center and let $v_j$ be its counterclockwise rotation by angle $t>0$. Draw a center uniformly and then one of the pair $(u_j,v_j)$ with equal probabilities. Multiply by an independent fair sign. For every center in triple $i$ use binary labels of mean equal to that sign times $\theta_i\in[-1,1]$. The response marginal is fair, $\E XY=0$ by the zero sums within triples, and the second moment is $I/2$ by rotational averaging. Hence $L=1$. For sufficiently small $t$ all lines are distinct, and any single-example query expectation is affine in $\theta$.

Consider a batch entirely from one center and containing both directions. Absorb the row signs into the labels and let $\bar y_1,\bar y_2$ be the two label averages. In coordinates aligned with the center the least-squares coefficients are
\[
   \bar y_1,\qquad
   \frac{\bar y_2-\bar y_1\cos t}{\sin t}.
\]
If the two counts are $j,k-j$ then the contribution to $\sin^2(t)$ times the conditional expected excess risk is
\[
 \tfrac12\left[\frac1j+\frac1{k-j}
          +2(1-\cos t)\theta_i^2-
           \left(\frac1j+\frac1{k-j}\right)\theta_i^2\right].
\]
Indeed the covariance is $I/2$, each row label has variance $1-\theta_i^2$, and the two averages are independent conditional on the design. Batches with just one direction have bounded minimum-norm fits. Batches meeting two centers also have bounded fits as $t\downarrow0$ for fixed $n,k$, since two limiting rows are independent and there are finitely many possible designs. Bounds are uniform on the cube. The event of all draws from the same center has probability $(3n)^{1-k}$. Conditional on the event, $j$ is binomial with parameters $k,1/2$. Consequently,
\[
 \sin^2 t\,R^{\rm test}=
    c_{n,k}\left(1-\|\theta\|^2/n\right)+o(1),\qquad
 c_{n,k}=\frac{(3n)^{1-k}}{2}
   \sum_{j=1}^{k-1}2^{-k}\binom kj\left(\frac1j+\frac1{k-j}\right)>0 .
\]
The same uniform convergence holds for scaled optimism because $0\le R_k\le1$. Given a finite query budget, choose $n$ sufficiently large for Corollary~\ref{lem:cube} and at least eight times that budget. Next take $t$ so small that the uniform remainder plus the scaled requested error is less than $c_{n,k}c_2/\sqrt n$. Any successful estimator would now estimate $\|\theta\|^2/n$ beyond the corollary's threshold.

Finally change the means on the rotated directions to the negatives of the original choices. This preserves the disclosed statistics. In the conditional display $1-\cos t$ becomes $1+\cos t$, so the limiting quadratic coefficient is strictly positive for every $1\le j<k$, since $1/j+1/(k-j)\le2$. The earlier coefficient is strictly negative in the limit. Both choices are perturbations from the same zero-mean law, with the same conditional second moments. Thus the sign change is in the distinct-position term itself for sufficiently small fixed $t$.
\end{proof}

Since $G$ converges design by design to its value at zero, the two signs also persist at sufficiently small positive penalties for a fixed witness law. Negative terms in the formula alone would not have implied indefiniteness.

\smallhead{A consequence for actual samples.}
No fixed number $N$ of independent paired observations suffices uniformly for these test or optimism targets either. Take $n=1$ in the construction and compare $\theta=0$ with $\theta=\delta>0$. The designs can be coupled identically and each label disagrees with probability $\delta/2$, giving total variation distance at most $N\delta/2$ for the sample. Choose $\delta$ so this is below $1/3$. Then choose $t$ small enough that the target separation exceeds twice the prescribed error by the displayed limit. Success probability $2/3$ on both laws would contradict the total variation bound. Here even $|e|=1$.

Ill-conditioned batches can be rare. The construction amplifies their effect on an unbounded squared-error scale. It does not show impossibility for clipped output, multiplicative error or a class with bounded inverse sample covariance moments. For fixed finite support, the earlier complete-table upper bound still applies to exact queries.

\subsection{Kernel ridge and the effective dimension}

Let $X$ be a square-integrable random feature in a separable real Hilbert space, including $X=\phi(Z)$ for a measurable kernel feature map. Assume $Y$ is square integrable, the population least-squares minimum is attained and positive, and the exact input law and second moments are disclosed. Take $\lambda>0$. Regard $K$ now as the integral operator on $L^2(P_X)$ of the kernel $(k-1)\E[H_{12}\mid x,z]$, and $v(x)=\E[e\mid X=x]$. The query for a mode $u$ is now $\E[u(X)e]$. In coordinates orthonormal for an atomic law these are exactly the original matrix and vector.

\begin{corollary}\label{c:rkhs}
With $a$ acting by multiplication, \eqref{eq:decomp} and $0\preceq K\preceq I-a$ still hold. For $S=\sum_{i=1}^{k-1}X_i\otimes X_i$,
\[
 \tr K\le\min\left\{\frac{k-1}{2},
     \E\tr[S(S+\lambda I)^{-1}]\right\},\qquad
 \E\tr[S(S+\lambda I)^{-1}]
 \le\tr[(k-1)\Sigma((k-1)\Sigma+\lambda I)^{-1}].
\]
The upper construction applies to the penalized objective with $h$ replaced by the smaller of $(k-1)/2$ and the last trace, up to additive constant query costs. A known nonpopulation ridge center costs at most one extra linear report.
\end{corollary}
\begin{proof}
The rank-two calculation applies to bounded inverse operators. Stack the tensor features in \eqref{eq:series} in a Hilbert direct sum and integrate their inner products over the random background. The feature norm squared is at most $(k-1)/2$ after rescaling. Thus the kernel factors via a Hilbert--Schmidt feature operator, whose squared Hilbert--Schmidt norm is the integrated diagonal. This proves the trace formula by Parseval and Tonelli, including nonatomic laws. The upper quadratic form inequality follows by substituting arbitrary square-integrable deterministic responses as before. Dropping a duplicate gives the first trace bound. For the second use operator concavity of $I-\lambda(S+\lambda I)^{-1}$. Indeed each quadratic form in the inverse is convex by the variational formula $\langle v,A^{-1}v\rangle=\sup_z(2\langle v,z\rangle-\langle z,Az\rangle)$ for $A\succeq\lambda I$. Apply Jensen to each basis vector and sum. The last trace is finite by the second-moment assumption.

The compact positive operator has a countable spectral expansion. For Gaussian probing one can first truncate at a finite index leaving operator norm at most $\epsilon/2$, by the trace bound. This avoids an infinite-dimensional standard normal vector. The extra linear term in Theorem~\ref{t:out} is integrable by the ridge bound on $DA$ and square integrability of the residuals. These statements concern information cost. For a fixed disclosed law one may use any measurable versions of the modes. With varying laws, one can equivalently compress to an increasing, countable sequence of finite simple-function spans dense in $L^2(P_X)$ and take the first compression within $\epsilon/2$ in Hilbert--Schmidt norm. A countable generating algebra of the feature space, Gram--Schmidt with zero vectors omitted and deterministic eigenspace tie breaking implement this choice measurably.
\end{proof}

\section{What bounded input scale changes}\label{sec:range}

In one dimension bounding the nonzero scale really does change the answer. The relevant width depends on the batch size as well. In higher dimensions even a unit-sphere restriction can leave the original rates intact.

\begin{theorem}[One-dimensional dynamic range]\label{t:range}
Suppose $d=1$ and $1/\kappa\le |X|\le1$ with $\kappa>1$. Write
\[
 W=\tfrac12\log(1+2(\kappa^2-1)/k),\qquad
 m=\max(1,W),\qquad a=1+\log_+(1/W),
\]
where $\log_+(v)=\max(0,\log v)$. Let $N=\epsilon^{-1}$ for deterministic estimation and $N=\epsilon^{-2/3}$ for randomized estimation. In the corresponding model of Theorem~\ref{th:cost} the minimax number $q$ of measurements for $R_k$ satisfies
\[
 1+q\ \asymp\ 1+\min\left\{N,\frac{m}{a}\big(1+\log_+(N/m)\big)\right\}.
\]
Constants are absolute, uniformly in $k,\kappa$ and small $\epsilon$. As before, the lower bound allows disclosure of both marginals. For $\kappa=1$ one knows $R_k=1-1/k$ without a measurement.
\end{theorem}

For fixed $k$ and fixed $\kappa>1$ both costs have logarithmic order. Uniformly at large range, the two regimes meet when the adjusted log width approaches the respective unrestricted cost. The additive one avoids claiming a positive cost for a nearly trivial class at coarse accuracy. The argument uses ideas related to the low numerical rank of Cauchy matrices \cite{bt}. It must control kernels averaged over random shifts and supply lower bounds for feasible response laws.

\begin{proof}
Put $b=(k-2)/(2\kappa^2)$ and $y(x)=\sqrt{x^2+b}$. The interval of $\log y$ has length $W$. With $S$ the sum of background squared inputs, $H_{12}=xz/(x^2+z^2+S)$, where $S\ge2b$.

\smallhead{Upper bound.}
Partition the interval of $\log y$ into $J=\lceil W\rceil$ equal parts. On each part let $v$ be the midpoint of the corresponding interval of $y^2$. In that part expand the inverse denominator in the first variable about $y(x)^2=v$. The relative error after the first $l$ geometric terms is at most
\[
 \left|\frac{y(x)^2-v}{v+y(z)^2+S-2b}\right|^l
 \le \tanh(W/J)^l\le e^{-c a l}.
\]
The bound follows since $\tanh w\le\min(w,\tanh 1)$ for $0<w\le1$. For the within-part block $K_j$ this gives a matrix $B_j$ with column space in the span of the $l$ vectors $\sqrt{p_x}x(y(x)^2-v)^i$ for $0\le i<l$. The entrywise absolute error is at most $e^{-cal}|(K_j)_{xz}|$ because the sign of the integrand does not depend on the background. If $P_j$ is projection onto that span, then
\[
 \tr((I-P_j)K_j)=\tr((I-P_j)(K_j-B_j))
 \le e^{-cal}(1+\sqrt l)\tr K_j .
\]
Indeed use the diagonal estimate on the first trace term and the Frobenius inequality on the second, with $\|K_j\|_F\le\tr K_j$. Sum over parts and apply the variational principle to the full matrix. As $\tr K\le1$, its spectral tail beyond $Jl$ is at most $C e^{-c'al}$. Consequently $\lambda_{2Jl+1}\le C e^{-c'al}/(Jl)$.

Measure the first $2Jl$ modes. In the randomized case add $Jl$ independent probes on the remainder. At constant confidence the error is bounded by $C'e^{-c'al}/(Jl)^u$, where $u=1$ or $3/2$, respectively. If $m\le N$, take $l=\lceil C''(1+\log(N/m))/a\rceil$, with a sufficiently large absolute constant. The ceiling costs only $O(1)$ when $a>1$ and otherwise fits the displayed order. One diagonal query completes the estimate. Use Theorem~\ref{th:cost} whenever cheaper. At $\kappa=1$, the normal equations annihilate the rank-one interaction and $a(x)=1/k$.

\smallhead{A lower spectral estimate.}
Take $2n$ positive inputs $x_i$ such that the $y_i=y(x_i)$ are equally spaced on the logarithmic scale in the upper half of the interval, including both endpoints. The step is $\delta=W/(2(2n-1))$. With the background all at magnitude $1/\kappa$, the interaction matrix on these positive inputs is
\[
 D_1 C D_1,\qquad (D_1)_{ii}=x_i/y_i,\quad
 C_{ij}=\frac{y_i y_j}{y_i^2+y_j^2}.
\]
Here $(D_1)_{ii}^2\ge1-e^{-W}$, by the lower endpoint of the full interval and the choice of the upper half. We claim that
\begin{equation}\label{e:cauchy}
 \lambda_{\min}(D_1 C D_1)\ge c\exp(-C_0 an/m)
\end{equation}
with universal constants. For completeness, put $s_i=y_i^2$ and $d_i=\prod_{j\ne i}(s_i+s_j)/|s_i-s_j|$. The inverse satisfies $|(C^{-1})_{ij}|=4C_{ij}d_i d_j$. Indeed for the matrix with entries $(s_i+s_j)^{-1}$ the $j$th inverse column consists of the residues at $-s_i$ of
\[
 \frac{\prod_{l\ne j}(z-s_l)}{\prod_l(z+s_l)}
 \frac{\prod_l(s_j+s_l)}{\prod_{l\ne j}(s_j-s_l)} ,
\]
as is seen by evaluation at all $s_i$. Rescaling both sides gives the formula. The underlying Cauchy matrix is positive definite by the Gram representation using $e^{-s_i t}$ on the positive half-line. Also
\[
 \log d_i\le2\sum_{j=1}^{2n}\log\coth(j\delta)
 \le \frac{2}{\delta}\int_0^{2n\delta}\log\coth v\,dv
 \le C_1 an/m .
\]
The integrand is decreasing, bounded by $\log(2/v)$ up to one, and exponentially decreasing afterwards. Each absolute row sum of $C$ is at most $\min(2n,1+2/\delta)$ by geometric decay. These estimates, the minimum diagonal bound and the row-sum bound on the inverse imply \eqref{e:cauchy}, absorbing the polynomial prefactors into the exponent.

\smallhead{Embedding the hard family.}
Distribute probability $w=1/(2kn)$ on each of $n$ slots, evenly over the two consecutive magnitudes $x_{2i-1},x_{2i}$ and independent signs. Use the remaining probability at $X=1/\kappa,Y=0$. In slot $i$ the response is binary with mean $\sign(X)\theta_i$ at the smaller magnitude and $-\sign(X)(x_{2i-1}/x_{2i})\theta_i$ at the larger one. Then $\E XY=0$, $L=nw$, and both marginals are fixed. All paid averages are affine in $\theta$. As in Lemma~\ref{lem:axes}, the parameter-dependent part of $R_k$ is $-(k-1)w\theta^\T M\theta/n$. The matrix $M$ is the averaged interaction compressed by disjoint two-entry columns $(1,-x_{2i-1}/x_{2i})^\T/2$. Their squared norms are at least $1/4$. The all-filler background has probability at least $1/2$, and all other contributions are positive semidefinite. Thus the smallest singular value of the quadratic coefficient is at least $c e^{-C_0 an/m}/n^2$.
With at most $n/8$ queries, the deterministic kernel-vertex argument and Theorem~\ref{th:quad} give respective error scales at least $c'e^{-C_0 an/m}/n^u$.

Finally take $n$ the integer part of a sufficiently small absolute constant times the minimum in the theorem, ignoring bounded values where the additive one suffices. If $N\le m$ then $a=1$ and $an/m$ is small. Otherwise write $z=N/m\ge1$. Taking the constant $\eta$ small gives $C_0an/m\le C_0\eta(1+\log z)$ while $N/n\ge z/(\eta(1+\log z))$. The resulting lower error exceeds $\epsilon=N^{-u}$ uniformly, since $z^{u/2}/(1+\log z)^u$ has positive infimum on $[1,\infty)$. This proves the lower bound.
\end{proof}

\begin{theorem}[Unit rows in several dimensions]\label{t:unit}
For $d\ge2$ both worst-case rates in Theorem~\ref{th:cost} hold even on the unit sphere with $Y\in\{-1,0,1\}$. Moreover for each fixed $k\ge2$ they have the same powers of $\epsilon$ already in dimension two with $\Sigma=\E XX^\T=I/2$, fair binary responses and $L=1$. In this latter assertion the constants may depend on $k$.
\end{theorem}
\begin{proof}
The case $d\ge k$ follows from the triangle family. Otherwise take $g=\min(d-1,n)$, $w=g/(4kn)$ and the slots of Lemma~\ref{lem:axes}, using $4096$ in place of $512$. Lift a scalar coordinate $x$ on axis $j$ to $\sqrt{1-x^2}\,e_0+x e_j$ and put the filler at $e_0$. Keep the original conditional labels, including zero at the filler. The extra coordinate has zero cross moment by sign symmetry. The compressed interaction matrix $M$ is block diagonal by axis. Reflecting one axis preserves the design law and all hat entries but negates its corresponding contrast.

On a given axis restrict to backgrounds with no point from this axis and at least one filler. Their probability is at least $1-1/2-1/4=1/4$. Other backgrounds add a positive semidefinite matrix to that principal block. Let $A\ge1$ be the squared norm of the background $e_0$ column after projecting off the other background columns. For first coordinates $x,z$ on the chosen axis, orthogonalizing the intercept against the slope $(x,z)$ and the other columns gives
\[
 H_{12}=\frac{xz}{x^2+z^2}\,
 \frac{A}{A+(z\sqrt{1-x^2}-x\sqrt{1-z^2})^2/(x^2+z^2)} .
\]
For equal magnitudes the last factor averages at least $(1+1/3)/2=2/3$ over signs. For unequal magnitudes it is at most one. The diagonal contrast is therefore at least $((1/2+1/8)(2/3)-2/5)/4=1/240$. Off-diagonal absolute row sums are at most $4/4095$. This proves a uniform positive spectral lower bound on $M$. Since $g\ge\min(d,n)/2$, the quadratic coefficient has minimum singular value at least $c\min(1,h/n)/n$. The same vertex and adaptive arguments prove the first claim.

For the final assertion at $k=2$ use the triangle family embedded into the plane. Each triangle gives second moment $I/2$ and mean zero. For $k\ge3$ set $d=2$, so $g=1$. Let $v_0$ be the contribution to the second diagonal moment from slots. Put filler mass $1/2-v_0$ at $e_1$ and $1/2-nw+v_0$ at $e_0$, with independent fair binary labels at both. Multiply each resulting row and its label by a common independent fair sign. This preserves every empirical loss and cross moment while centering the rows. The covariance is now isotropic and the population loss is one. Retain just the all-$e_0$ background for the positive spectral estimate. Its probability is at least $(1/4)^{k-2}$. The quadratic coefficient now carries factor $(k-1)w^2$, at least $c_k/n^2$. This suffices for fixed $k$.
\end{proof}

The construction hides separation in angles instead of row lengths. Bounded population leverage alone cannot force the one-dimensional logarithmic rate. A minimum angular separation, limited input precision or a uniform bound on the conditioning of sampled subdesigns would impose different restrictions.

\section{Fixing the measurements before the inputs are known}\label{sec:before}

The upper estimators depend on the input law. Fix instead a deterministic finite menu before the analyst learns either marginal. The analyst then obtains the exact answers, both complete marginal distributions and the entire joint second moment. Postprocessing may be randomized. Even discontinuous tests do not resolve the following obstruction.

\begin{theorem}[Order of disclosure at fixed loss]\label{th:before}
In dimension two let $X$ be a unit vector and $Y$ a fair sign. Restrict to finite laws with $\E XY=0$, so the optimal population loss is $L=1$. For every deterministic finite menu of real-valued single-row functions,
\[
 \inf_{\widehat R}\ \sup_{P}
 \E|\widehat R-R_k(P)|\ \ge\ \frac12(1-2/k).
\]
Thus the limiting worst-case expected absolute error as $k$ grows is $1/2$, irrespective of the number of tests in the finite menu for each $k$.
\end{theorem}

\begin{proof}
Include the two entries of $XY$ in the menu vector $f$. For a unit vector $x$ and a fair sign $\zeta$, let $F_x^+$ have $X=\zeta x,\ Y=\zeta$ and $F_x^-$ have $X=\zeta x,\ Y=-\zeta$. Write $F_x^0=(F_x^++F_x^-)/2$, and
\[
 g(x)=\E_{F_x^+} f-\E_{F_x^0} f .
\]
Reversing the sign of the label reverses this contrast. Restrict $x$ to an open arc of length less than $\pi$. Since the range is finite dimensional and separable, for every $\eta>0$ there are two distinct $x,z$ on the arc with $\|g(x)-g(z)\|<\eta$. Indeed cover the range by countably many balls of radius $\eta/3$ and use uncountability. These two directions are linearly independent. No continuity has been invoked.

Choose once and for all a finite list $u_j$ on the arc whose $g(u_j)$ form a basis of the span of the contrasts. Write
\[
 (g(x)-g(z))/2=\sum_j c_j g(u_j),\qquad
 \rho=\sum_j|c_j|\le C_f\eta
\]
for a menu-dependent finite constant. Give two unnormalized laws the following components, omitting zero corrections.
\begin{center}\small
\begin{tabular}{@{}lll@{}}
\toprule
Mass & Law $P$ & Law $Q$\\
\midrule
$1/2$ & $F_x^+$ & $F_x^0$\\
$1/2$ & $F_z^-$ & $F_z^0$\\
$|c_j|$ & $F_{u_j}^{-\sign c_j}$ & $F_{u_j}^0$\\
\bottomrule
\end{tabular}
\end{center}
Divide by the common mass $1+\rho$. The contrasts cancel exactly. Both marginals agree term by term, and both cross moments are zero because $Q$ has independent fair labels. The common second-moment disclosure therefore gives $L=1$ under both laws.

On the event that all $k$ latent components under $P$ are main components, solve $x^\T\beta=1$ and $z^\T\beta=-1$. This fits the batch exactly, including the reflected rows. On the complementary event the zero predictor has cost one. Hence $R_k(P)\le1-(1+\rho)^{-k}$. Under $Q$ the expected cost conditional on any design is $1-\rank(D)/k\ge1-2/k$. Because the transcripts coincide, one expected error is at least half the separation. Send $\eta$ to zero for the fixed menu and $k$. The constant estimator $1/2$ gives the matching limiting upper bound.
\end{proof}

The adverse pair may require arbitrarily close directions and large fitted coefficients. It never requires small response variance or a vanishing population loss. The proof does not rule out randomized menus chosen before disclosure, infinite lists of tests, a known finite catalogue or a fixed lower bound on the eigenvalues of the design covariance.

\section{From exact averages to noisy reports and samples}\label{sec:noise}

A factor $1/\sqrt{p_x}$ in a linear test can be large. Its square cancels the sampling probability in a second-moment calculation. Suppose throughout this section that
\[
 \E[e^2\mid X]\le\sigma^2,\qquad \E e^4\le\nu
\]
for known constants $\sigma,\nu\ge1$. We study the original $R_k$. Let $Z$ denote the vector with entries $e\ind_{\{X=x\}}/\sqrt{p_x}$. Then $\E Z=v$ and $\E ZZ^\T\preceq\sigma^2 I$. A bound only on conditional \emph{variance} would miss the squared conditional mean. Without a fourth-moment condition the single diagonal report also needs attention.

\smallhead{A two-scale design in every dimension.}
We use the full-activity case of the sign construction in~\cite[Lemma 5]{labels} and give the argument here. Set $h=\min(d,k)$ and $\beta=1/(100k)$. Choose a uniform axis $j\in\{1,\ldots,h\}$ and an independent fair orientation $\eta$. Independently take $(a,\xi)=(\beta/(1-\beta),1)$ with probability $1-\beta$ and $(1,-1)$ otherwise. For a parameter $\theta\in[-1/2,1/2]^h$, let $S$ be a fresh sign of mean $\theta_j$ independent of the other choices given $j$. Set $X=\eta a\,\mathbf e_j$ and $Y=\eta\xi S$, with $\mathbf e_j$ the coordinate vector. Both marginals are fixed. Since $\E a\xi=0$, the population fit can be zero and $L=1$.

For constants $D_0$ and $\gamma$ independent of $\theta$,
\[
 1-R_k=D_0+\gamma\|\theta\|^2/h,\qquad
 \gamma=\frac{k-1}{h}\E\frac{\xi_1\xi_2 a_1 a_2}{a_1^2+a_2^2+T}\ge\frac18.
\]
Indeed $D_0$ is the diagonal contribution. Distinct positions interact only on the same axis, an event of probability $1/h$. Given this event, $T$ is the energy of the remaining rows on that axis. With probability at least $.99$ every scale in the batch is small. Then the ratio is $1/(2+N)$ for $N$ binomial with parameters $k-2,1/h$. A negative term needs a large scale on one of the first two rows and has magnitude at most $1/2$. Jensen's inequality gives a lower bound $.99/(2+k/h)-\beta\ge h/(4k)$ on the expectation, proving the claim.

\subsection{An oracle with error proportional to standard deviation}

On a real test $f$ the answer may be any value within $\tau\sqrt{\operatorname{Var}(f)}$ of its expectation. Denote this idealized oracle by $\mathcal V(\tau)$. It returns constants exactly. It differs from bounded-query $\mathrm{STAT}$ and from conventional $\mathrm{VSTAT}$ with its range and low-variance floor \cite{feldman}. The normalizations concern a population oracle. We impose no privacy rule.

\begin{theorem}[Precision and interaction for $\mathcal V$]\label{t:var}
For $d\ge k\ge2$ and small $\eps$, let $q_1,q_2,q_*$ be deterministic costs with one, two and arbitrarily many rounds. If $0\le\tau\le c_{\sigma,\nu}\eps$, then
\[
 \log(1+q_1)\asymp\log(k/\eps)+k\tau^2/\eps^2,\qquad
 \log(1+q_2)\asymp\log(1+q_*)\asymp\log(k/\eps)+k\tau^2/\eps .
\]
The two-round construction uses one scalar follow-up. In every dimension the upper bounds hold with $h$ replacing $k$. The exponential terms alone give lower bounds in every dimension, even for randomized algorithms with both marginals disclosed. Specifically,
\[
 q_1^{\rm rand}\ge\tfrac16\exp(c h\tau^2/\eps^2),\qquad
 q_*^{\rm rand}\ge\tfrac16\exp(c h\tau^2/\eps).
\]
These bounds leave open the deterministic baseline at $d<k$ under the moment restrictions. For $\tau\ge C\eps$ even randomized algorithms with arbitrarily many rounds cannot solve the problem uniformly.
\end{theorem}

\begin{proof}
Use the leading $m=\min(|\mathcal X|,\lceil 8h/\eps\rceil)$ modes and write $B$ for the square root of the truncation, represented as an $m$-by-$|\mathcal X|$ matrix. With $w=Bv$, the omitted quadratic term is at most $\eps/8$, and $\|w\|\le1$. A direction $g\in\R^m$ gives a report on $g^\T w$ by querying $g^\T BZ$. The error is at most $\tau\sigma\|B^\T g\|$. The separate diagonal report costs at most $\tau\sqrt\nu$ in error.

\smallhead{A common list of projections.}
For $0<r\le1$ and $\sigma\tau/r$ sufficiently small there is a list of at most
\[
 C m\log(2+m)\exp(C\sigma^2\tau^2 h/r^2)
\]
directions such that any two feasible points in the unit ball differ by less than $r$. Here feasibility uses the reported intervals with the stated upper radii. To see this, set $b=1+16\sigma\tau\sqrt h/r$. For a given unit vector $z$ take $g$ to have projection along $z$ in $[b,b+1]$ and perpendicular component $g_\perp$ with $\|B^\T g_\perp\|\le2\sqrt h$. A standard normal draw satisfies these conditions with probability at least $c\exp(-C b^2)$ by independence and $\tr(B^\T B)\le h$. We have $\|B^\T g\|\le 2\sqrt h+b+1$. Then $r|\langle g,z\rangle|>2\sigma\tau\|B^\T g\|$ with slack at least $rb/2$ if $\sigma\tau/r\le1/16$. For the uniform argument also require $\|g_\perp\|\le2\sqrt m$ at only a constant probability loss. A Euclidean net of mesh $1/(16\sqrt m)$ has at most $(1+32\sqrt m)^m$ points by volume comparison. The slack survives moving from a net point to a neighboring direction. A union bound on independent trials gives the list. One may choose the first rational list satisfying the strict separation on the compact sphere, using an enlarged constant. Existence follows by continuity, and the test is Borel. A feasible point $\tilde w$ may be chosen by minimizing squared norm over the compact intersection.

Take $r=\eps/8$ to use $\|\tilde w\|^2$ directly. Alternatively take $r=\sqrt{\eps/8}$ and ask for $(B^\T\tilde w)^\T Z$. If its answer is $z_0$, use $2z_0-\|\tilde w\|^2$. The error for this part is at most $2\sigma\tau+r^2$. Together with the diagonal and tail this proves the upper bounds.

\smallhead{Lower bounds.}
Theorem~\ref{th:cost} gives the deterministic baseline using the unit-input triangle construction with $\sigma=\nu=1$. For the exponential bounds take the two-scale design above. Write a test on its two labels as $a_0(X)+b(X)Y$. Its mean is $c+h^{-1}\sum_j u_j\theta_j$, where $u_j=\E[\eta\xi b(X)\mid j]$. For $\|\theta\|_\infty\le1/2$ the standard deviation is at least
\[
 \sqrt{3/4}\,(\E b(X)^2)^{1/2}\ge \sqrt{3/4}\,\|u\|/\sqrt h .
\]
For independent fair signs $s_i$, compare $\theta=s/4$ and $\theta'=(1/4+C_1\eps)s$. The targets are more than $2\eps$ apart for a sufficiently large fixed $C_1$. A fixed query has a common midpoint answer except with probability at most $2\exp(-c h\tau^2/\eps^2)$ by the sign tail bound. For a fixed seed every one-round query is fixed. On each query let both oracles give the midpoint when permitted and their own exact answer otherwise. The transcripts coincide outside an event of probability at most $2q_1\exp(-c h\tau^2/\eps^2)$. Under equal priors, success probability $2/3$ on both laws requires this event bound to be at least $1/3$. With $\tau\ge C\eps$ Cauchy--Schwarz gives common midpoint answers to \emph{every} query on a fixed pair, even with interaction.

For unrestricted rounds use $\theta=0$ and $\theta'=C_2\sqrt\eps\,s$ with sufficiently large fixed $C_2$. Follow the exact zero-parameter transcript. Each query on it admits that same answer under the alternative except with probability at most $2\exp(-c h\tau^2/\eps)$ over signs. The alternative answers with the null mean whenever possible and its own mean otherwise. The first disagreement must lie on the null path. The same union bound proves the result, averaging over seeds in both arguments. Neither answering rule needs access to the analyst's internal randomness.
\end{proof}

The polynomial factors hidden by the logarithms may differ. The proof separates the one-round and interactive tasks under an idealized standard-deviation error model. The precision ceiling uses the present variance model. The estimates here are proved directly, without importing a bounded-query theorem.

\subsection{Individual paired observations}

\begin{theorem}[Labelled sample cost]\label{t:iid}
With the original disclosure, replace all paid averages by $N$ independent paired observations. The number sufficient at success probability $2/3$ is
\[
 O\left(\frac{\nu+\sigma^2}{\epsilon^2}+
                  \frac{\sigma^2\sqrt h}{\epsilon}\right).
\]
At fixed $\nu,\sigma$ this is sharp up to constants in every dimension, even with $|e|=1$, $\|X\|\le 1$ and both marginals known. For $d\ge2$ the lower bound also holds on unit inputs.
\end{theorem}
\begin{proof}
Estimate the diagonal term by its sample mean and $v^\T K v$ by
\[
 \frac{1}{N(N-1)}\sum_{i\ne j}Z_i^\T K Z_j .
\]
Both are unbiased. The diagonal variance is at most $\nu/N$. Put $C=\Cov(Z)$. Expanding the second statistic around $v$ gives a sum of a linear term and a centered-pair term. Distinct pairs with only one shared observation have zero covariance in the centered part. Thus its total variance including the linear term is
\[
 \frac{4v^\T K C K v}{N}
  +\frac{2\tr(K C K C)}{N(N-1)}
 \le\frac{4\sigma^2}{N}+\frac{2\sigma^4 h}{N(N-1)}.
\]
Use $\|K\|_{\op}\le1$, $\tr(K^2)\le h$, and a union bound with Chebyshev. This is a second-order $U$-statistic argument, following \cite{hoeff} and related to sample-based estimators in \cite{dicker,kong}.

For the converse, observing a row of the two-scale design reveals exactly one sign $S$ with mean $\theta_j$ on a uniform axis $j$, together with independent auxiliary randomness. Compare constant parameters $1/4$ and $1/4+64\epsilon$. For small $\epsilon$ the target gap is at least $4\epsilon$ and one-observation relative entropy is $O(\epsilon^2)$ by the Bernoulli formula. Pinsker's inequality yields $\Omega(\epsilon^{-2})$.

Next compare zero to a mixture $\theta_j=b s_j$ with $b=\sqrt{24\epsilon}$ and independent fair signs $s_j$ fixed across observations. Each alternative has the same target, separated from the null by at least $3\epsilon$. Under the null the likelihood ratio of one observation for fixed signs is $1+b s_j S$. Taking two independent sign vectors and averaging their product gives
\[
 1+\chi^2=\E_{s,s'}\left(1+\frac{b^2}{h}\sum_j s_j s_j'\right)^N
 \le \cosh(Nb^2/h)^h\le\exp\left(N^2 b^4/(2h)\right).
\]
For $N\le c\sqrt h/\epsilon$ total variation is less than $1/3$, precluding two testing errors at most $1/3$. The larger of the two lower bounds controls their sum up to a factor of two. For unit inputs at $d\ge k$ use the rank-preserving triangle family at $n=k$ instead. Even revealing its plane gives just a uniform index and a sign of mean $\theta_j$ after multiplying the response by the plane orientation. The gain coefficient is bounded below by an absolute constant, so increasing the two numerical separation constants proves the same rate.

\smallhead{Unit rows when $2\le d<k$.}
Here $k\ge3$. Repeat the two-scale experiment with $m=\lfloor h/2\rfloor$ axes, so $m\ge h/3$ and $m+1\le d$. Append a coordinate $\sqrt{1-a^2}$ to the input. The new row is a unit vector and the extra cross moment vanishes by orientation symmetry. The observed law contains exactly the same information about the sign means as the original coordinate experiment. A simultaneous reflection of a single design column preserves the batch projector and reverses the corresponding sign parameter, leaving every other parameter unchanged. Thus the quadratic gain has no mixed terms. By symmetry it equals $D_0'+\gamma'\|\theta\|^2/m$.

The old gain coefficient satisfies
\[
 \gamma\ge\frac{k-1}{m}\left(\frac{.99}{2+(k-2)/m}-\beta\right)
 \ge(1-1/k)(.99/2-.01)
\]
since $2m\le k$. For the constant term the projector gains rank at most one, hence $0\le D_0'-D_0\le1/k$. At all sign means equal to one, adding a coordinate cannot reduce the fit gain. This evaluation is valid because the same sign experiment defines the quadratic polynomial on the entire cube. Therefore $\gamma'\ge\gamma-1/k>1/10$ for $k\ge4$. For $k=3$ we have $m=1$ and the first bound gives $\gamma'\ge 2(.99/3-1/300)-1/3>1/10$. Both tests above still work with $m$ in place of $h$ and a gap greater than $2\epsilon$. In the remaining case $d=1$, unit inputs force $R_k=1-1/k$ by the normal equations, so the two magnitudes matter.
\end{proof}

The sample construction reuses the same observations across modes and assumes exact access to $K$. It does not follow from independent noisy estimates of every entry. Variance control also does not give a uniform bound on sensitivity to replacing one row, which a direct privacy calibration would require.

\section{Computation and the cost of an average}\label{sec:implement}

Direct enumeration of the conditional expectation in Theorem~\ref{th:kernel} can involve $|\mathcal X|^{k-2}$ backgrounds. There is a randomized alternative using only unlabeled observations to build the measurement functions. Recall that the disclosure includes the exact finite input law. Thus independent draws from this law need no joint queries.

\begin{proposition}[Approximating the query functions]\label{prop:cheap}
Write $n_X=|\mathcal X|$. For any fixed law the randomized estimate in Theorem~\ref{th:cost} can be implemented at accuracy $O(\epsilon)$ and constant confidence with $O(k/\epsilon^2)$ independent input backgrounds, polynomial arithmetic cost in $n_X,d,k,1/\epsilon$, and the same order of paid measurements. For a simultaneous operator-norm approximation of $K$ to $\epsilon$, $O(k\log(2+\min(h,n_X))/\epsilon^2)$ backgrounds suffice. Independent repetition of the estimation algorithm, including new paid measurements, $O(\log(2/\delta))$ times and a median yield failure probability at most $\delta$.
\end{proposition}
\begin{proof}
For one random background of $k-2$ rows build the matrix $C$ using every proposed pair in the definition of $K$, without taking the background expectation. The fixed-background argument gives $0\preceq C\preceq bI$ for $b=(k-1)/2$ since $\tr C\le b$. Also $\E C=K\preceq I$, so
\[
 \|C-K\|_{\op}\le b,\qquad
   \E(C-K)^2=\E C^2-K^2\preceq b K\preceq bI.
\]

\smallhead{Simultaneous approximation.}
Matrix Bernstein \cite{tropp} applied to both signs for the average $\widetilde K$ of $M$ independent copies gives
\[
 \Pp\{\|\widetilde K-K\|_{\op}>\epsilon\}
 \le 2 n_X\exp\left(-\frac{M\epsilon^2}{2b+2b\epsilon/3}\right).
\]
One can even replace $2n_X$ by $8(h+1)$ if $M\epsilon\ge\sqrt{Mb}+b/3$. Indeed let $u$ be a unit top eigenvector of $K$. The upper variance proxy $Mb[K+(1-\|K\|_{\op})uu^\T]$ for the sum has norm exactly $Mb$ and trace at most $Mb(h+1)$. Use it on both sides in the intrinsic-dimension version \cite[Theorem 7.3.1]{intrinsic}. These inequalities give the operator guarantee.

\smallhead{Estimating one law.}
The vector $v$ is unknown but fixed independently of the backgrounds. Since $0\le v^\T C v\le b$ and $\E v^\T C v\le1$, the variance of $v^\T \widetilde K v$ is at most $b/M$. Also $\E\tr \widetilde K\le h$. Augment each background with one independent row to compute the single-row leverage $a_j(x)$ for all $x$. The number $\E_P[a_j(X)e^2]$ lies in $[0,1]$ whatever the background. The measurement using the average of the $a_j$ therefore differs from the desired diagonal term by a random error of mean square at most $1/(4M)$.

For $M$ a sufficiently large multiple of $k/\epsilon^2$, Markov and Chebyshev give a joint event of probability at least $0.95$ where both scalar errors are at most $\epsilon$ and $\tr\widetilde K\le100h$. Conditional on this event, the quadratic form remaining after removing $m$ leading modes of $\widetilde K$ is at most $\min(1+\epsilon,100h/(m+1))$. Thus the same projections and fresh probes as in Section~3, with enlarged absolute constants, give error $O(\epsilon)$ at conditional probability at least $0.9$. This step requires no uniform bound over other possible response laws. Independent repetitions followed by a median give the stated confidence. All matrices have dimensions polynomial in the stated quantities. This uses real arithmetic with standard matrix factorization and spectral routines.
\end{proof}

The construction entails a dense support-by-support matrix, linear solves and access to the exact input law. With singular designs one may form the projectors directly, and in numerical work one must choose rank tolerances. No polynomial bit or conditioning guarantee is implied. In particular the separated scales in Lemma~\ref{lem:axes} can become exponentially small.

\section{Checks on finite populations}

\subsection{Centered training loss}
\smallhead{Direct enumeration.}
In 18 small cells including singular designs and positive penalties the direct average and the kernel expression agreed within $2.1\cdot10^{-15}$. A separate numerical quadrature over twelve slices checked the score identity with maximum discrepancy $1.1\cdot10^{-4}$. Eight additional designs checked the change of basis in Lemma~\ref{lem:axes}. The maximum entrywise error in $B^\T M B=I/64$ was below $4\cdot10^{-17}$. For five of these designs full enumeration also checked the fitted-loss identity within $1.2\cdot10^{-13}$. The first 18 tests use arbitrary conditional sign means and check an algebraic identity for projection gains. They do not enforce the population normal equations in every case. The later risk checks use population-normalized residuals. These diagnostics check implementation and normalization. They cannot test uniform minimax optimality.

\smallhead{Digit images as a discrete input law.}
We fixed eight seeds (19601--19608) and sampled 192 distinct images per seed from the scikit-learn digits dataset. Each resulting set defines a uniform population. Use the first six centered, whitened principal coordinates and an intercept. Set $Y=1$ for digits 5 through 9 and $-1$ otherwise. For this numerical check take $\lambda=0.01$ on the displacement from the population optimizer to reduce ill-conditioning. We draw fresh batches with replacement within each population. In the reference calculation we use $1-\mathbf e^\T H\mathbf e/k$, replacing the average squared residual by its known expectation, one. The reference uses 32,768 batches per cell. The measurement design uses 768 independent backgrounds as in Proposition~\ref{prop:cheap}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrr rrrrr@{}}
\toprule
$k$ & Reference & $m$ & Diagonal & Leading & Gaussian & Hybrid & Full \\
\midrule
16&.54678&8&29.01&18.64&14.81&19.94&3.54\\
&&24&29.01&3.84&9.02&4.30&3.54\\
&&48&29.01&3.50&6.85&3.58&3.54\\
&&96&29.01&3.52&5.45&3.54&3.54\\
\addlinespace
32&.78278&8&9.02&6.63&4.45&5.97&1.15\\
&&24&9.02&1.35&2.74&1.37&1.15\\
&&48&9.02&1.17&2.10&1.16&1.15\\
&&96&9.02&1.15&1.69&1.15&1.15\\
\addlinespace
64&.89429&8&2.13&1.61&1.15&1.53&.34\\
&&24&2.13&.33&.72&.42&.34\\
&&48&2.13&.34&.56&.34&.34\\
&&96&2.13&.34&.47&.34&.34\\
\bottomrule
\end{tabular}
\caption{The reference is a mean fraction. The five right columns are root mean square differences from the independent reference in units of $10^{-3}$. Leading modes, Gaussian probes and the half-and-half hybrid use $m$ linear measurements in addition to one diagonal query. The endpoints use zero and all 192 linear measurements. Probe variances are integrated analytically.}\label{tab:check}
\end{table}

Gaussian probes were best among the three equal-budget methods at eight measurements. By 24 measurements direct truncation was competitive with or better than the hybrid. The full-matrix mean estimates were $.54652,.78308,.89422$, respectively, while raw reference estimates without the control were $.54667,.78237,.89423$. Monte Carlo standard errors of the three controlled reference means were $.00044,.00023,.00012$, conditional on the populations. The full estimates also have simulation error. A truncated method can therefore appear closer to the reference in a finite run. The eight populations can overlap. This comparison measures approximation of a specified finite-law functional. It gives no evidence of out-of-population accuracy or end-to-end speedup.

\subsection{Prediction on an independent draw}

\smallhead{Risk identities.}
We integrated over all input and label lists for 36 small cells, with $k=2,3,4$ and $\lambda=0,0.2,2$, including singular designs. For each cell we compared direct fitting and prediction on the whole finite law against the three risk formulas in Theorem~\ref{t:out}. The maximum discrepancy was $3.5\cdot10^{-14}$ rounded upward. The two-row formula for $G_{12}$ at positive penalties agreed within $6.5\cdot10^{-14}$. The construction of Theorem~\ref{t:separation} was separately enumerated with two triples, parameters $(.6,-.8)$, and angles $.01,.001,.0001$ radians. At $k=3$ and the smallest angle, the signed changes in test error relative to zero conditional means, multiplied by $\sin^2 t$, were $-.00781249$ and $+.01302083$. Both signs agree with the computed limits. The numerical checks also covered 80 Cauchy eigenvalue bounds and 24 favorable-background matrices in Theorem~\ref{t:unit}.

\smallhead{Ordinary ridge.}
Using the same eight finite digit populations as above, we fitted ordinary ridge, penalizing all seven coefficients including the intercept. At each batch size we used 16,384 independent batches per population, paired across penalties. For every fitted model the exact fresh-test risk on its finite population follows from the whitened design and the fitted coefficients. Direct averaging over all 192 inputs was used as an extra check on the first 100 fits per cell. All columns except the first two are in units of the population minimum loss.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$k$ & $\lambda$ & Training & Penalized & Fresh test & Optimism & MC s.e.\\
\midrule
8 & .01 & .1018 & .1142 & 10.6428 & 10.5409 & .0425\\
8 & 1 & .2366 & .3786 & 2.0178 & 1.7812 & .0015\\
16 & .01 & .5463 & .5471 & 2.0619 & 1.5157 & .0030\\
16 & 1 & .5577 & .6152 & 1.6766 & 1.1190 & .0016\\
32 & .01 & .7815 & .7817 & 1.3149 & .5334 & .0010\\
32 & 1 & .7824 & .8004 & 1.2809 & .4985 & .0009\\
\bottomrule
\end{tabular}
\caption{Means over eight fixed populations. Optimism subtracts unpenalized training loss from fresh-test loss before rounding. The last column gives Monte Carlo standard error for optimism, conditional on the populations.}\label{tab:ridge}
\end{table}

At $k=8$ the smaller penalty has less than half the training loss yet over five times the fresh-test loss of the larger one. This difference shrinks considerably at $k=32$. The population design, feature extraction and labels are fixed before batch sampling. The certified disclosure model grants exact moments. These results concern refitting on that finite population and do not measure generalization to a shifted population. They were collected as a follow-up after examining the centered experiment. Only two penalties were compared.

\subsection{Reusing labelled samples}

For a smaller finite example we drew 12 digit records without replacement (seed 19601), using the same binary rule, a constant and the first whitened principal component. The uniform law on these rows has population loss $.88333$. Enumerating all $12^4$ ordered batches at $k=4$ gives $R_4=.46697$. We compared the estimator of Theorem~\ref{t:iid} with averaging the normalized optimized loss on disjoint groups of four labelled examples. Both are unbiased and use the same $N$ observations. The first spends additional computation on the disclosed input law.

For exact standard deviations let $W=a(X)e^2+2Z^\T K v$. By the orthogonal decomposition in Theorem~\ref{t:iid}, the variance of the entire estimator is
\[
 \operatorname{Var}(W)/N+2\tr(K C K C)/(N(N-1)).
\]
This includes the covariance between the diagonal estimate and the linear projection of the pair estimate. For the disjoint estimator divide the enumerated batch variance by $N/4$.
\begin{table}[ht]
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
 &\multicolumn{2}{c}{All pairs}&\multicolumn{2}{c}{Disjoint batches}\\
\cmidrule(lr){2-3}\cmidrule(l){4-5}
$N$ & Exact s.d. & Simulated RMSE & Exact s.d. & Simulated RMSE\\
\midrule
8 & .20673 & .21463 & .26273 & .26125\\
32 & .08412 & .08492 & .13136 & .13009\\
128 & .03963 & .03978 & .06568 & .06602\\
\bottomrule
\end{tabular}
\caption{Sampling error in units of the population minimum, using 8,192 independent trials per row and the exact kernel. The comparison concerns one small law.}
\end{table}

The analytic standard deviations favor reuse at these three budgets. No uniform dominance over the disjoint estimator is assumed. Separately we sampled $M=8,32,128$ independent backgrounds for the kernel in Proposition~\ref{prop:cheap}. Over 1,024 estimates per budget the respective mean operator errors were $.0910,.0455,.0225$. This diagnostic holds $k$ fixed and cannot establish the dependence on $k$.

\smallhead{Checks of the two-scale construction.}
For the paired-sample converse, 14 exact experiments integrate 17,469 design count vectors and compare the gains before and after the unit-row embedding. The 12 smaller cases also agree with a direct numerical pseudoinverse calculation to within $1.7\cdot10^{-14}$. Sixteen small sign-mixture experiments give the stated likelihood second moment exactly. A separate rational test on 25 designs checks the unlifted gain and a test function's variance against its slope bound. These are finite checks of the formulas.

\section{Scope and further questions}

A bounded training objective and an unbounded test objective can use the same design and still require radically different information. Test error here is an expected squared loss without clipping. Quantifying the exact measurement cost under inverse-moment restrictions, or obtaining matching lower bounds for standard ridge under fixed positive penalty, remains open. The one-dimensional result controls a radial range. In higher dimension a useful geometric restriction must also confront near dependencies among rows. The paired-sample rate is sharp in all dimensions under the stated moment bounds. The same order holds for unit inputs when $d\ge2$. In one dimension, fixing the magnitude instead determines the target. The noisy-query bounds leave polynomial factors open. Efficient finite-precision algorithms would also need to charge for feature conditioning, moment disclosure and specification of the scalar functions.

\end{document}